\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathrm d}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\date{}
\title[Orderings of divisor counts along powers]{Prescribed orderings of divisor counts along powers}
\hypersetup{pdftitle={Prescribed orderings of divisor counts along powers},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the twelfth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
For each positive integer $j$ prescribe a total ordering with ties on
a fixed finite set of labels. We prove that the orderings can be
realized by the numbers of divisors of the $j$th powers of fixed
integers if and only if they eventually stabilize and every final
tie is permanent. The realizing integers can be pairwise coprime
and have the same number of distinct prime divisors. The ratios of
their divisor polynomials can stay uniformly as close to one as
desired on the entire nonnegative real axis. An integral construction
by mixed finite differences prescribes all nonnegative intersections
of two such polynomials at rational nodes, including their
multiplicities. For total multiplicity at most three, including
the origin, we attain the least possible common degree under the
same uniform approximation and arithmetic constraints. We also
approximate smooth and holomorphic functions by normalized logarithmic
ratios subject to exact interpolation conditions.
\end{abstract}
\maketitle

\section{Orderings at all positive powers}
Let $\tau(n)$ count the positive divisors of a positive integer $n$.
If $n=\prod_{a=1}^s p_a^{e_a}$ with distinct primes $p_a$ and
$e_a\ge1$, write
\begin{equation}\label{divpoly}
 P_n(T)=\prod_{a=1}^s(1+e_a T),\qquad P_n(j)=\tau(n^j)
 \quad(j=1,2,\ldots).
\end{equation}
The second equality follows by choosing the exponents of each divisor
independently. We call $P_n$ the divisor polynomial of $n$. Its roots
are negative reciprocals of positive integers and its constant
coefficient is one. Conversely every finite list of positive
integers gives a polynomial of this form, including repeated exponents.
Concatenating two lists multiplies their polynomials.

A weak order on $r$ labels is a total order of a partition into
tie classes. We read the classes from the smallest value to the
largest. Thus the order at $j$ specifies every strict comparison
and every equality of the $r$ counts at that power.

\begin{theorem}\label{order}
Let $r\ge2$ and let $(\preceq_j)_{j\ge1}$ be weak orders on
$\{1,\ldots,r\}$. There are integers $n_i>1$ satisfying
\[
 i\preceq_j k\quad\Longleftrightarrow\quad
 \tau(n_i^j)\le \tau(n_k^j)
\]
for every $i,k,j$ if and only if the following conditions hold.
\begin{enumerate}
\item The orders are constant from some point onwards.
\item Any two labels tied in the eventual order are tied at every power.
\end{enumerate}
Under these two conditions, let $J\ge0$ be an integer such that the
order is constant for $j>J$.
For every $\eps>0$ and positive integers $M,H$, one may choose
pairwise coprime $n_i$ with all prime divisors larger than $H$ and
all exponents larger than $H$ and divisible by $M$. The polynomials
have the same degree, at most
\begin{equation}\label{size}
 (r-1)(2^J+J2^{J-1}),
\end{equation}
and satisfy
\begin{equation}\label{near}
 \sup_{T\ge0}\left|\log\frac{P_{n_i}(T)}{P_{n_k}(T)}\right|<\eps
 \qquad(1\le i,k\le r).
\end{equation}
\end{theorem}

For instance every finite sequence of rankings with ties can be
followed immediately by any fixed strict ranking. A tie that persists
for infinitely many powers forces identical exponent multisets, by
polynomial identity and factorization of \eqref{divpoly}. Distinct
integers can have such lists on disjoint prime supports.

The polynomial formula in \eqref{divpoly} is the standard divisor
formula \cite{HW}. For general real polynomial graphs, Ghys \cite{Gh}
classifies the permutations produced immediately to the two sides
of a common intersection. Here comparisons are prescribed at separated
arguments, and the allowed polynomials have all their linear factors
in the discrete family $1+eT$. The proof first builds a pair of such
products with prescribed crossings. The sign of a mixed difference
controls the whole half-line. We then combine very small changes of
the logarithmic ratios to prescribe each order. The same construction
gives a density theorem with forced zeros in Section~\ref{sec:approx}.

Part~11 of this series \cite{Hao} characterizes the simultaneous ratios
of two divisor counts at finitely many prescribed powers. Its
Corollary~2.4 gives an arithmetic grid of attainable ratio vectors.
Such a grid already gives arbitrary finite rankings. Indeed, for
each label choose a vector on the grid with the desired rank at
each power. Represent these vectors by pairs of divisor polynomials
and multiply all ratios by the product of all denominator polynomials. The
resulting polynomials are divisor polynomials and the orders are
unchanged. Theorem~\ref{order} controls the entire remaining sequence
as well as the uniform error and the degree. The proof below is
independent of the representation theorem.

\section{Exact contact at rational points}
\begin{theorem}\label{roots}
Let $\rho_1,\ldots,\rho_d$ be a multiset of positive rational numbers,
possibly empty. Let $z\ge1$ be an integer. There are two divisor
polynomials $P_+,P_-$, each of degree $2^{d+z-1}$, such that
$P_+-P_-$ has a zero of order $z$ at zero and its positive real
zeros are precisely the prescribed multiset, counted with multiplicity.
Their logarithmic ratio can be made arbitrarily small in supremum
norm on $[0,\infty)$. All exponents may be taken above any prescribed
bound and divisible by any given positive integer $M$.
\end{theorem}

\begin{proof}
Put $\eta_i=1/\rho_i$. For later use we permit some $\eta_i=0$
in the construction, with $d$ then counting all entries. These
entries supply no finite positive zeros. Choose $L$ divisible by
$M\prod_i\operatorname{den}(\eta_i)$, using reduced denominators,
and by every prime at most $2^d$. Put
\[
 u_i=L2^{i-1},\qquad
 d_I=1+\sum_{i\in I}u_i,\qquad v_I=\sum_{i\in I}\eta_i u_i
 \quad(I\subseteq\{1,\ldots,d\}).
\]
The $v_I$ are integer multiples of $M$. The $d_I$ are prime to $L$
and pairwise coprime. Indeed a common prime would divide the
difference of two distinct binary subset sums after division by $L$.
This difference has absolute value less than $2^d$, forcing the
prime to divide $L$.

Take $W=M\prod_I d_I$. Fix positive multiples $W_1,\ldots,W_z$ of
$W$. The Chinese remainder theorem gives arbitrarily large $Z$ with
\[
 Z\equiv v_I\pmod {d_I}\quad(\text{all }I),\qquad
 Z\equiv0\pmod M .
\]
For $J\subseteq\{1,\ldots,z\}$ put
\[
 a_{I,J}=\frac{Z+\sum_{j\in J}W_j-v_I}{d_I}.
\]
These are positive integer multiples of $M$ once $Z$ is large,
and all tend to infinity. Assign $1+a_{I,J}T$ to $P_+$ for
$|I|+|J|$ even and to $P_-$ otherwise. The two products have
the stated degree.

Let $k=d+z$, $C=(k-1)!\prod_i u_i\prod_j W_j$, and for
$(s,t)\in[0,1]^d\times[0,1]^z$ write
\[
 B(T,s,t)=1+ZT+\sum_i s_i u_i(1-\eta_i T)+T\sum_j t_j W_j .
\]
At the vertex corresponding to $I,J$ this is $d_I(1+a_{I,J}T)$.
For $Z\ge 2\sum_i\eta_i u_i$ we have $B\ge1+ZT/2$ for $T\ge0$.
The terms $\log d_I$ cancel on summing over $J$ since $z\ge1$.
The fundamental theorem of calculus in each coordinate now gives
\begin{equation}\label{diff12}
 \log\frac{P_+(T)}{P_-(T)}
   =-C T^z\prod_i(1-\eta_i T)
          \int_{[0,1]^k} B(T,s,t)^{-k}\,\dd s\,\dd t.
\end{equation}
Indeed, each coordinate difference in our order contributes a
minus sign and the $k$th derivative of the logarithm contributes
$(-1)^{k-1}(k-1)!$. The formula holds for negative increments as
well as positive ones. The integral is positive and real analytic
near every finite nonnegative point. The logarithmic ratio and the
difference of the products have identical vanishing orders there.
This proves the claim about zeros.

The right side of \eqref{diff12} is bounded in absolute value by
\[
 C'\frac{T^z(1+T)^d}{(1+ZT/2)^{d+z}}\ll Z^{-z},
\]
uniformly for $T\ge0$ and $Z\ge2$, with all increments fixed. This
gives the approximation assertion.
\end{proof}

\begin{example}\label{small}
The exponent lists $(2,2,61)$ and $(1,12,20)$ give
\[
 (1+2T)^2(1+61T)-(1+T)(1+12T)(1+20T)=4T(T-2)(T-4).
\]
Thus the first integer has more divisors at power one, fewer at power
three, and more at every power from five on. The counts agree exactly
at powers two and four. Degree three is minimal here since the
difference also vanishes at zero. This example uses fewer factors
than the general construction.
\end{example}

\begin{corollary}\label{indep}
Given any finite set $E$ of positive integers, there are coprime
integers $a,b>1$ for which $\tau(a^j)=\tau(b^j)$ exactly on $E$,
and the two counts are multiplicatively independent at every other
positive integer $j$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{roots} with simple positive zeros at $E$ and
logarithmic error less than $\log 2$. Assign distinct primes to all
occurrences of the exponents. Multiplicatively dependent integers
larger than one are powers of a common integer, by dividing their
proportional prime valuation vectors by their coordinate gcds.
If unequal, their larger to smaller ratio is at least two.
\end{proof}

\subsection{Minimum degree for total multiplicity at most three}
\begin{proposition}\label{low}
In Theorem~\ref{roots} put $k=d+z$. If $k\le3$, the least possible
common degree is $k$, even with the prescribed lower bound and
divisibility of the exponents and with arbitrarily small uniform
logarithmic error.
\end{proposition}
\begin{proof}
The prescribed roots of the nonzero difference have total
multiplicity $k$, giving the lower bound. Write
$P_E(T)=\prod_i(1+E_iT)$ for a list $E$. In all the constructions
below, the entries of $E,F$ tend to infinity through multiples of
$M$ and $E_i/F_i\to1$ for each $i$. This suffices because
\[
 \sup_{T\ge0}\left|\log\frac{P_E(T)}{P_F(T)}\right|
 \le\sum_i|\log(E_i/F_i)|.
\]
Indeed, each factor ratio lies between $1$ and $E_i/F_i$.

If $d=0$, use the following pairs of lists, adding a large integer
$h$ to every entry and then multiplying by $M$.
\[
 \begin{array}{c|cc}
 k&\text{first list}&\text{second list}\\ \hline
 1&(0)&(1)\\
 2&(0,2)&(1,1)\\
 3&(1,5,6)&(2,3,7)
 \end{array}
\]
For each row the two monic products $\prod_i(X+e_i)$ differ by a
nonzero constant. Translation and scaling preserve this property,
so $P_E-P_F$ is a nonzero multiple of $T^k$.

Suppose $d>0$. Write the reciprocals of the positive nodes in
nondecreasing order as $A/D$ and, when $d=2$, $(A+L)/D$, where
$A,D$ are positive integers and $L\ge0$ is integral. Put $N=DM$.
We construct lists $U,V$ of length $k$ with all entries congruent
to $A$ modulo $N$. Set $E_i=(U_i-A)/D$ and $F_i=(V_i-A)/D$.
Then, for $T>0$,
\begin{equation}\label{normal}
 P_E(T)-P_F(T)=(T/D)^k\,\Phi(D/T-A),\qquad
 \Phi(X)=\prod_i(X+U_i)-\prod_i(X+V_i).
\end{equation}

In the following constructions $h$ tends to infinity through positive integers. For $k=2$ put $p=1+Nh$, $q=p+N$, $a=A+Nh$, $b=a+N$.
Use $U=(pa,qb)$ and $V=(pb,qa)$. Then $\Phi(X)=N^2X$,
so the prescribed roots are both simple.

For $k=3$ the following cyclic arrangement cancels the constant term of $\Phi$.
\[
 U=(p(c-u),qc,r(c+u)),\qquad V=(pc,q(c+u),r(c-u)).
\]
On expanding the two products we obtain
\[
 \Phi(X)=uX\big[(2r-p-q)X+(r(p+q)-2pq)c+r(q-p)u\big].
\]
If $z=2$, put $n=1+Nh$, $p=n-N$, $q=n+N$, $r=n$, $u=N$ and
$c=A+Nh$. This gives $\Phi(X)=2N^3(c+n)X$, so the difference
in \eqref{normal} has a double root at zero and one simple positive
root at $D/A$.

If $z=1$, restrict $h$ to $h\equiv1\bmod 2N$. Put
\[
 \begin{aligned}
 n&=(h^2+1)/2,& p&=n-Nh,& q&=n+Nh,& r&=n-2N^2,\\
 t&=A+2L+N,& u&=Nt,& c&=thr-2L.&&
 \end{aligned}
\]
Now $2r-p-q=-4N^2$ and $r(p+q)-2pq=-2N^2$, giving
\[
 \Phi(X)=-4N^3tX(X-L).
\]
Thus \eqref{normal} gives a simple zero at zero and both prescribed
positive roots, including a double root when $L=0$. In both cubic
constructions $p,q,r\equiv1\bmod N$, $c\equiv A\bmod N$ and
$N\mid u$. In the quadratic construction $p,q\equiv1\bmod N$
and $a,b\equiv A\bmod N$. Hence all required congruences hold.
In each case $U_i,V_i\to\infty$ and $U_i/V_i\to1$ as $h\to\infty$,
so the same holds after normalization.
\end{proof}

\begin{example}\label{three}
Take the three exponent lists
$A=(2,2,37)$, $B=(1,12,12)$ and $C=(2,7,12)$ on disjoint prime
supports. Direct multiplication gives
\[
 \begin{aligned}
 P_A-P_B&=4T(T-2)^2,\\
 P_A-P_C&=10T(2-T)(1+2T),\\
 P_B-P_C&=2T(2-T)(1+12T).
 \end{aligned}
\]
At $T=1$ the three counts in the order $A,B,C$ are $342,338,312$.
At $T=2$ they all equal $1875$. For every real $T>2$ we have
$P_B<P_A<P_C$. Thus at a single common intersection two curves
are tangent while the third crosses both.
\end{example}

\section{Realizing the entire sequence}
\begin{proof}[Proof of Theorem~\ref{order}]
A nonzero difference $P_{n_i}-P_{n_k}$ has finitely many real roots
and constant sign for large $T$. Taking the maximum of finitely many
cutoffs proves necessity of both conditions.

For sufficiency, give every label its integer rank from $0$ to
$r-1$ at each position, using the same rank within a tie class
and increasing ranks with increasing values. Denote these by
$b_{i,j}$ and the eventual ranks by $b_{i,\infty}$. For any pair
of products $P_+,P_-$ and any rank $b$, the factor
\begin{equation}\label{assign}
 P_+^b P_-^{r-1-b}
\end{equation}
has degree independent of $b$ if both products have the same degree.
The logarithm of the ratio of two such factors is the rank difference
times $\log(P_+/P_-)$.

Use Theorem~\ref{roots} first with $z=1$ and positive zeros
$1,\ldots,J$. Let $g_\infty$ be the logarithmic ratio, exchanging
the two products to make it positive for $T>J$. Choose its uniform
norm below $\eps/(2(r-1))$. Its limit as $T\to\infty$ is strictly
positive. In \eqref{diff12} divide the numerator and the denominator
inside the integral by $T^k$. The leading numerator is nonzero as
every $\eta_i$ is positive, and $B/T$ tends uniformly to a function
bounded below by $Z/2$. Thus
\[
 \delta=\inf_{T\ge J+1}g_\infty(T)>0 .
\]
Assign \eqref{assign} with ranks $b_{i,\infty}$.

If $J\ge1$, for each $1\le j\le J$ build another pair with $z=1$
and positive zeros $\{1,\ldots,J\}\setminus\{j\}$. Choose its
logarithmic ratio $g_j$ positive at $j$ and with
\[
 \|g_j\|_\infty<\frac{\min(\delta,\eps)}{2J(r-1)}.
\]
Multiply the product for label $i$ by \eqref{assign} with the new
pair and rank $b_{i,j}$. At each initial position $j$ only $g_j$
affects comparisons. For $T\ge J+1$ each strict eventual comparison
has initial gap at least $\delta$ in logarithms and is changed by
less than $\delta/2$. Eventual ties are preserved because the labels
have equal ranks in every factor. The norm bounds also give
\eqref{near}. For $J=0$ the first pair suffices.

The first pair uses $2^J$ exponents on each side. Each remaining
pair uses $2^{J-1}$. Formula \eqref{assign} yields \eqref{size}.
Use different primes above $H$ for all exponent occurrences across
all labels, including labels with identical polynomials.
\end{proof}

\subsection{A sharp crossing count for two labels}
For a comparison with an eventual strict order, write
$\sigma_j\in\{-1,0,1\}$ for its signs, with zero meaning equality.
Let $E$ be the finite set of ties. For each consecutive pair $a<b$
in the ordered complement of $E$, mark the interval $(a,b)$ if
\[
 \sigma_a\sigma_b\ne(-1)^{b-a-1}.
\]
Only finitely many intervals are marked. Denote their number by $D$.
\begin{proposition}\label{cross}
Among all realizations of these signs the least number of positive
real zeros of the difference of the divisor polynomials, counted
with multiplicity, is $|E|+D$. This minimum is attainable under
\eqref{near} and the prime and exponent restrictions in
Theorem~\ref{order}.
\end{proposition}
\begin{proof}
Each tie costs at least one zero. Between consecutive nonzero samples,
the parity of the number of roots counted with multiplicity determines
the sign change. Each marked interval therefore costs at least
one extra zero. Initial ties before the first nonzero sample impose
no such parity restriction. Prescribe simple zeros at all ties and
one additional nonintegral rational point in every marked interval.
Theorem~\ref{roots} realizes precisely this multiset. Order the two
products to agree with the first nonzero sample and propagate the
signs by parity.
\end{proof}

\section{Approximation with exact interpolation}\label{sec:approx}
For two lists of equal length write
\[
 g(x)=\sum_{a\in E_+}\log(x+a)-\sum_{a\in E_-}\log(x+a),
\]
where $E_\pm$ are multisets of positive exponents. For $x>0$ this
equals $\log(P_+(1/x)/P_-(1/x))$. On a disk of radius smaller than
every exponent we use the individual branches real at zero.

\begin{theorem}\label{density}
Fix a monic polynomial $V(x)=\prod_{i=1}^d(x-\eta_i)$ with
$\eta_i\in\Q_{\ge0}$, allowing repetitions and $V=1$. Fix positive
integers $z,M,H$. Use pairs of lists of equal length whose entries
are multiples of $M$ greater than $H$, for which
$P_+-P_-$ vanishes to order at least $z$ at zero and $g$ vanishes
at the zeros of $V$ to at least their indicated orders. Fill in the
removable singularities of $g/V$. For every $A>0$ and integer $b\ge0$,
these quotients are dense in $C^b([0,A],\R)$ in its usual norm.
On $|x|\le A$, with the additional restriction that every exponent
exceeds $A$, they also approximate, through any prescribed finite
derivative order, every function holomorphic on a larger concentric
disk and real on its real diameter.
\end{theorem}
\begin{proof}
Append $l$ zeros to the list of $\eta_i$ in Theorem~\ref{roots}
for a fixed integer $l\ge0$. Write $k=d+l+z$. After substitution
of $T=1/x$ into \eqref{diff12}, the quotient for the resulting
pair is
\[
 \frac{g_Z(x)}{V(x)}=-C x^l
 \int_{[0,1]^k}\left(Z+x+
       \sum_{i=1}^{d+l}s_i u_i(x-\eta_i)+\sum_j t_jW_j
                     \right)^{-k}\,\dd s\,\dd t .
\]
On any fixed closed complex disk centered at zero, the expression
in parentheses is $Z+O(1)$ uniformly. For large $Z$ the logarithms
are holomorphic there. Multiply the identity by $V$ before extending
it from the positive axis. The displayed integral then gives the
holomorphic continuation of the quotient across the zeros of $V$. It follows that
\[
 Z^k g_Z(x)/V(x)=-C x^l+O(Z^{-1})
\]
uniformly on that disk. For a real number $\alpha$ repeat the pair
on each side the nearest integer to $|\alpha|Z^k/C$ times, exchanging
the sides when necessary. Rounding changes the quotient by
$O(Z^{-k})$. This realizes approximations to $\alpha x^l$ by finite
lists with integral multiplicities.

Concatenating pairs adds their logarithmic ratios and preserves all
orders of vanishing required in the statement. Hence all real
polynomials can be approximated on closed disks. Taylor approximation
on a slightly larger disk and Cauchy's formula give the holomorphic
assertion including derivatives. For the real interval, approximate
the $b$th derivative by a real polynomial using the Weierstrass
theorem, integrate $b$ times and match the initial derivatives.
Approximate the resulting polynomial with its derivatives as above.
\end{proof}

\clearpage
\section*{Computational checks}
The source archive includes two Python scripts and their output in
\texttt{anc/}. The script \texttt{check.py} tests the mixed difference
construction, prescribed orders of contact and the ordering on a
whole final interval in a three-label example.
The script \texttt{check\_low\_degree.py} verifies the identities in
Proposition~\ref{low} for finite parameter sets and the counts in
Example~\ref{three}. The proofs are independent of these tests.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on divisor counts along powers as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with proofs, computational checks and preparation of the English manuscript. Their assistance included deriving and testing the minimum-degree constructions for total multiplicity at most three and the three-way intersection example. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}